\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,calc}
\usepackage[margin=0.87in]{geometry}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Three exceptional values in a Fibonacci set: a sharp bound for more sums than differences}
\author{Zackary Loevseth}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every finite real set with at least ten elements, all but at most three of which are nonnegative Fibonacci values, has at least as many differences as sums. Consequently the maximum number of Fibonacci values in an integer more-sums-than-differences set with exactly three exceptional elements is six, resolving the fixed-count part of Chu's Question 3.4. The lower-bound witness was previously reported. For the upper bound, a budget for exceptional entries reduces the possible core sizes and bounds the number of free points. Bidirectional Fibonacci index compression then reduces all comparisons to finite exact lists even for arbitrary real exceptions. Two separate exhaustive implementations and an independent reconstruction agree on 12,402 terminal cases, including 1,033 ties and no strict wins. The full result is computer-assisted. Earlier Lean checks cover the reported witness; the accompanying Lean source checks selected finite-real-set budget and conditional reduction theorems, not the complete upper bound. No priority, general wildcard-count formula or asymptotic claim is made.
\end{abstract}
\section{Statement and relation to previous work}\label{statement-and-relation-to-previous-work}

Let \(\mathcal F=\{0,F_2,F_3,\ldots\}\), with \(F_2=1,F_3=2\) and the Fibonacci recurrence. A finite set \(A\) is MSTD (more sums than differences) if \(|A+A|>|A-A|\), counting distinct values of all ordered pairs, including equal entries. In the integer problem \(M(3)\) denotes the maximum of \(|A\cap\mathcal F|\) among MSTD sets with exactly three entries outside \(\mathcal F\).

\textbf{Theorem.} If a finite set of real numbers has at least ten elements and all but at most three of them are nonnegative Fibonacci values, it has at least as many differences as sums. Consequently \textbf{M(3) = 6} in the integer problem of Chu, Question 3.4, first part.

This is a computer-assisted proof with two separate exhaustive implementations and an additional independent reconstruction. The archived Lean file checks the displayed witness and auxiliary arithmetic; a later partial formalization verifies the actual finite-real-set accounting in Sections 2--3 and conditional reduction consequences. All unbounded parameters are eliminated below before computation.

The question is the fixed-count part of Chu's Question 3.4, not the growth problem. The example and lower bound of six were already reported, with Codex CLI credited for the witness and finite reduction, in \href{https://github.com/the-omega-institute/trureturing/issues/45231}{trureturing issue 45231}, opened by ElonSG on 17 December 2026. The issue also reported preliminary exclusions for core sizes 11 and 12 and left the remaining certificate prospective. The witness is \[
 A=\{1,2,3,5,8,9,13,15,16\}.
\] The three non-Fibonacci entries are 9, 15 and 16. Its sums fill the integers from 2 to 32 except 27. Its differences fill the integers from \(-15\) to \(15\) except \(\pm9\). The counts are 30 and 29.

For the upper bound choose any \(k=|A|-3\ge7\) Fibonacci elements as the core \(B\). The other three points \(x,y,z\) are distinct and outside \(B\). They may themselves be Fibonacci values, and we allow arbitrary real points throughout. Suppose for contradiction that \(A\) has more sums than differences.

\section{1. Core facts}\label{core-facts}

Use \(F_2=1,F_3=2,F_{i+2}=F_{i+1}+F_i\), with 0 separate. Let \(S=B+B\), let \(D\) consist of the strictly positive differences of \(B\), and put \[
 \delta=1+2|D|-|S|,\qquad T=3k+5-\delta .
\]

We use the following facts of \href{https://arxiv.org/pdf/2612.25432v1}{Chu v1, Lemmas 2.3--2.5}. We recall the details to specify the two implementations, including the initial indices.

\begin{itemize}
\tightlist
\item
  The nontrivial equalities of unordered sums are \(0+F_{i+2}=F_i+F_{i+1}\) for \(i\ge2\), \(2F_j=F_{j-2}+F_{j+1}\) for \(j\ge4\), \(2=0+2=1+1\), and \(4=1+3=2+2\). Indeed, the distinct nonconsecutive positive pairs are uniquely determined by their sum by Zeckendorf uniqueness. Consecutive pairs give single Fibonacci values, and doubles reduce as listed. The double of 2 reduces to the nonconsecutive pair 1 and 3. All resulting reduced forms from doubles are different. Hence a sum has at most two unordered representations. A support, the set of core entries appearing in representations of a given sum, has size at most four. All size-four supports contain 0.
\item
  Each positive difference has at most three representations. For \(F_j-F_i\) with \(j\ge i+2\), the value lies in \([F_{j-1},F_j)\), so such a representation is unique and gives a Fibonacci value only for \(i=j-2\). The other possibilities are consecutive pairs and subtraction of 0. For \(i\ge3\) the three representations of \(F_i\) in the full sequence are \(F_i-0,F_{i+1}-F_{i-1},F_{i+2}-F_{i+1}\). For 1 they are \(1-0,2-1,3-2\). Only representations with endpoints in the core count.
\item
  Write \(a,b\) for the numbers of repeated sums involving four and three vertices respectively and \(t\) for the number of triply represented positive differences. Each four-vertex equality induces two pairs of equal positive differences, and each three-vertex equality induces one. The converse follows by rearranging the difference equality. Triples of equal differences cost two redundancies instead of three pairs. Hence \[
   |S|=k(k+1)/2-a-b,\qquad
   |D|=k(k-1)/2-2a-b+t,\qquad
   \delta=(k-1)(k-2)/2-3a-b+2t .
  \]
\item
  The useful bound is \(\delta\ge(k-3)(k-4)/2\). Without 0, \(a=t=0\) and \(b\le k-2\) by the distinct middle terms. With 0, split the positive indices into maximal consecutive runs of lengths \(l_i\). Write \(\epsilon=1\) when 1, 2 and 3 are all present, and 0 otherwise. Then \(a=\sum_i(l_i-2)_+\) and \(t=\sum_i(l_i-3)_+ + \epsilon\). Thus \(3a-2t=\sum_{l_i\ge3}l_i-2\epsilon\). Each double relation uses its own consecutive pair consisting of the middle term and the next value, so \(b\le k-1-\#\text{runs}\). If \(\epsilon=1\) then \(3a-2t\le k-3\). If \(\epsilon=0\) and a short run occurs there are at least two runs, giving \(3a-2t\le k-2\) and \(b\le k-3\). In the remaining case the first run starts above 1 and has length at least three. Neither of its first two entries can be doubled in a relation since the required smaller positive entry is absent. Thus \(b\le k-4\) and \(3a-2t\le k-1\). In each case \(3a+b-2t\le2k-5\), proving the bound.
\end{itemize}

\section{2. A budget for adding three points}\label{a-budget-for-adding-three-points}

For \(u\notin B\) write \[
 N_u=\{|u-b|: b\in B\}\setminus D,\quad d_u=|N_u|,\quad
 h_u=|(u+B)\cap S|+\mathbf1_{2u\in S}.
\] Call \(u\) anchored when \(h_u>0\), and free otherwise. Precisely the anchored points belong to \[
 C(B)=\big((S-B)\cup\{s/2:s\in S\}\big)\setminus B.
\] These definitions apply to any finite real core. A free point has \(d_u=k\). Indeed, an old distance gives \(u+b'=b+b''\) after rearranging, and two identical distances give \(2u=b+b'\).

There are \(3k+6\) unordered sum slots beyond the original core, including repetitions of a point. At least \(h_x+h_y+h_z\) slots fall in \(S\). Each new positive distance adds two signed differences. With \(U=N_x\cup N_y\cup N_z\), strict sum dominance therefore requires \[
 h_x+h_y+h_z+2|U|\le T. \tag{1}
\] In particular some point satisfies \(3h_u+2d_u\le T\), by adding the three individual expressions and using \(d_u\le |U|\).

The following observation bounds what \(h\) old sum slots can accomplish. Every \(b\in B\) with \(|u-b|\in D\) occurs in the support of at least one old sum \(u+b'\). After removing all these entries, repeated distances can only come from distinct pairs summing to \(2u\). Thus \(k-d_u\) is at most the union size of the supports of the \(h_u\) old sums. These are distinct since \(u\notin B\). The support bound gives \[
 k-d_u\le 4h_u,\qquad k-d_u\le3h_u+1,\qquad
 k-d_u\le 2h_u+\min(h_u,a+b)+\mathbf1_{a>0}. \tag{2}
\] For the last inequality, each repeated sum can cover one more than two vertices, and all four-vertex supports share the same additional vertex 0. A sharper bound sometimes comes from adding the \(h_u\) largest support sizes, even without correcting for intersections.

For \(k\ge11\), the core bound gives \(T\le10\) (the upper bound decreases thereafter). The point satisfying \(3h+2d\le10\) would have \(10\le3h+d\) by (2). This forces \(d=0,3h=10\), impossible. Only \(7\le k\le10\) remain.

\section{3. When a point is free}\label{when-a-point-is-free}

Here is the step that permits an exhaustive search even when a point lies outside Chu's candidate list. Suppose \(x\) is free. Put \(r=T-2k=k+5-\delta\). For each \(u=y,z\) define \[
 g_u=|(x+B)\cap(u+B)|,\quad
 s_u=|\{(b,c)\in B^2:b+c=x+u\}|,\quad
 e_u=|N_u\setminus N_x|.
\] Then \(g_u\le3\) by the difference bound since \(u\ne x\), and \(s_u\le4\) by the sum bound. An overlap \(|x-b|=|u-c|\) uses either equal signs or opposite signs. The first type has at most \(g_u\) instances (swap the two core labels in the equal-sum description), and the second at most \(s_u\). Thus \(d_u\le e_u+g_u+s_u\).

All \(x+B\) sums are new relative to \(S\). Count them first. In addition to \(h_u\), we lose the \(g_u\) slots in \(u+B\) meeting \(x+B\), and also the slot \(x+u\) if \(s_u>0\). These count disjoint slots, including across \(y,z\), even if actual sum values coincide. Writing \(E=|U\setminus N_x|\), the stronger budget is \[
 \sum_{u=y,z}(h_u+g_u+\mathbf1_{s_u>0})+2E\le r. \tag{3}
\] Each \(e_u\le E\). The quantity \(g_u+\mathbf1_{s_u>0}+e_u\) is at least \(\mathbf1_{d_u>0}\) and at least \(d_u-3\). Consequently \[
 H(u)=h_u+\max\{\mathbf1_{d_u>0},d_u-3\},\qquad H(y)+H(z)\le r. \tag{4}
\] Each \(H\ge2\). For \(h=0\) it is \(k-3\), for \(h=1\) we have \(d\ge k-4\) by (2), and for larger \(h\) it is immediate. For \(k\ge8\), \(r\le3\) by the deficit bound. We are therefore left only with \(k=7,4\le r\le6,\delta\le8\). Three free points would require \(r\ge8\), and two require \(r=6\).

\textbf{Exactly two free points.} Say \(x,y\) are free and \(z\) anchored. By (3), \(g_y+\mathbf1_{s_y>0}+2e_y\le6\), where \(7\le g_y+s_y+e_y\). If \(s_y=0\), then \(g_y\le3\) forces the cost to be at least 11. If \(g_y=0\), then \(s_y\le4\) forces the cost to be at least 7. Thus \(x+y\in S\) and \(|x-y|\in D\). Enumerate both as the unordered pair \(\{(s-d)/2,(s+d)/2\}\), for \(s\in S,d\in D\), with \(z\in C(B)\).

\textbf{Exactly one free point.} Let \(y,z\in C(B)\) and \(B'=B\cup\{y,z\}\). If \(x\notin C(B')\), it contributes \(k+2\) distinct new positive distances beyond \(B'\), which already adds at least \(m=\max(d_y,d_z)\) beyond \(B\). The sum budget would require \(h_y+h_z+2m+4\le r\). But \(h_u+d_u\ge2\) by (2) for both partners, making the left side at least 8. Hence \(x\in C(B')\).

One implementation shortens that last list only when \(h_y+h_z+2m>r\). For a partner \(u\) with \(d_u=m\), (1) implies \(N_x\cap N_u\ne\varnothing\), as otherwise \(|U|\ge k+m\). The two signs force \(x\in(S-u)\cup(u+D)\cup(u-D)\). The other implementation uses the whole list \(C(B')\). Both keep anchored partners only if \(H(u)\le r-2\), a necessary individual condition by (4).

\section{4. Finite index compression}\label{finite-index-compression}

We give the constants explicitly, adapting Chu's compression method in Lemma 2.6 and Appendix A. For a pair of caps \((P,G)\), replace the first positive Fibonacci index by its minimum with \(P\), and each subsequent gap by its minimum with \(G\). Rebuild the increasing list from these data. Keep 0 fixed.

For each row below this preserves in both directions every zero relation among the indexed Fibonacci values with integer coefficient absolute sum at most \(L\).

\begin{longtable}[]{@{}lrrr@{}}
\toprule\noalign{}
Use & \(L\) & \(P\) & \(G\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Single-point profiles & 8 & 5 & 6 \\
Three anchored points & 20 & 7 & 10 \\
One or two free points & 48 & 9 & 14 \\
\end{longtable}

To see this, set \(\phi=(1+\sqrt5)/2\), \(\psi=-1/\phi\), and write \(Q(X)=\sum c_iX^i\) for a relation. Binet's formula makes vanishing equivalent to \(Q(\phi)=Q(\psi)\). Equal conjugates of this form are integers, by reducing the polynomial modulo \(X^2-X-1\). When all indices are at least \(P\), the conjugate at \(\psi\) has absolute value at most \(L\phi^{-P}<1\). Thus both evaluations must vanish. This simultaneous vanishing is invariant under any common translation of indices staying above the threshold.

For a gap separating a lower part ending at index \(n\ge2\) from an upper part starting at least at \(n+G\), write \(Q=Q_0+Q_1\) and let \(L_0,L_1\) be their respective coefficient norms. Suppose the whole relation holds and \(Q_1(\phi)\ne0\). The product of its two conjugates is a nonzero integer. Since \(|Q_1(\psi)|\le L_1\phi^{-n-G}\), we obtain \[
 \phi^{n+G}/L_1\le |Q_1(\phi)|\le L_1\phi^{-n-G}+L_0\sqrt5 F_n .
\] Here the upper bound follows by subtracting the lower block's conjugates. Now \(\sqrt5 F_n/\phi^n=1-(-1)^n\phi^{-2n}\le1+\phi^{-6}\), so \[
 \phi^G\le L^2\left(\phi^{-4-G}+(1+\phi^{-6})/4\right).
\] This is false for every row. Both strict numerical inequalities already hold at the lower bound \(809/500<\phi\), checked by integer arithmetic in \textnormal{code/check.py}. Thus the upper polynomial vanishes at both conjugates, and the lower block itself gives a zero relation. The converse follows by addition. This split holds before and after shortening the gap to \(G\). Translating the upper block preserves its simultaneous vanishing. Applying these steps and the first-index translation proves the assertion, including blocks with all coefficients zero.

The tiny preliminary cap \((3,3)\) used only by program A preserves all core sum equalities by their classification in §1. Ordinary equalities span gaps at most two between participating indices, and the special identities requiring 1 retain exactly the same initial indices when 1 occurs. This suffices for the core deficit and supports.

The coefficient budgets account for the following comparisons.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each anchor is given by \(b+c-d\) or \((b+c)/2\). Equality of two expressions, equality with a core point, and the individual profile \((h,d)\) depend only on which of these expressions coincide. In fact, \(u+b'=b+c\) marks both endpoints \(b,c\) as having old distances, and every old distance is marked. Among unmarked endpoints the only repeated distances come from midpoint pairs \(2u=b+c\). Two expressions have comparison norm at most eight after clearing denominators.
\item
  For the final anchored test, a comparison of two sums uses four terms. With no midpoint the norm is at most 12. If some midpoint occurs, doubling gives at most \(6+6+6+2=20\).
\item
  For two free points their formulas at denominator two have numerator norm at most four. The third point has norm at most six at this denominator. With one free point, each entry of \(B'\) has norm at most six at denominator two. A free point from \(B'+B'-B'\) has norm at most 18 there. After cancelling common terms, at most two occurrences of this point are needed, giving at most \(2\cdot18+2\cdot6=48\). If the free point is a midpoint over \(B'\), all four entries have numerator norm at most 12 at denominator four. This also gives 48.
\end{enumerate}

All relevant distinctness and difference equalities reduce to sum equalities, since \(a-b=c-d\) iff \(a+d=c+b\). This preserves counts, profiles and free status in the full tests, without preserving ordering or signs. In particular equality of absolute distances is a disjunction of two such equalities. No integrality or non-Fibonacci filter is imposed after compression. An original counterexample must survive as a real counterexample in one of these finite lists.

\section{5. Reproducible exhaustion}\label{reproducible-exhaustion}

Here are the loops and all pruning rules. The files \textnormal{code/direct.cpp} (A) and \textnormal{code/relations.cpp} (B) implement them independently. All values tested for equality are integers scaled by four. The largest index used by A, including its preliminary tests at sizes 11 and 12, is bounded by the allocated index 109. For full tests \(k\le10\) the largest anchored index is at most 97, and for free cases at most 93. The displayed loose cap of 109 covers the earlier stages as well. The Fibonacci array and all intermediate linear forms fit signed 128-bit arithmetic since \(1000 F_{109}<2^{127}\). Program B uses 64-bit masks only at the middle stage, where the largest index is \(5+9\cdot6=59\). Endpoint masks use at most nine vertices in a one-free expanded core and ten in the main search.

\begin{itemize}
\tightlist
\item
  Use a bit for inclusion of 0. For \(j\) positive entries, the capped words are all choices of first index in \([2,P]\) and \(j-1\) gaps in \([1,G]\). To refine any capped word at larger caps, keep each sub-cap coordinate and independently replace each saturated coordinate by every value from its old cap up to and including its new cap. These are exactly its possible refined words. No original word is lost.
\item
  For all-anchored triples, A starts at \((3,3)\), testing if some \(h\ge1\) could satisfy \(3h+2d\le T\) using the largest support sizes from §2. It refines the survivors to \((5,6)\). B starts directly at \((5,6)\), using base-six words and computing \(a,b,t\) by index bit masks from §1. It uses the last inequality of (2) to test the same necessary condition with a different coverage estimate. A includes redundant checks at 11 and 12. B uses §2 for all \(k\ge11\).
\item
  At \((5,6)\) enumerate all anchors and retain the core if some anchor satisfies \(3h+2d\le T\). Refine to \((7,10)\). Regenerate all anchors there. A constructs a sorted set of old sums and positive differences and performs direct membership tests. B groups the labelled equalities \(u+b_l=b_i+b_j\) or \(2u=b_i+b_j\) by the value of \(u\). It counts distinct labels and covered endpoints as in §4. Each uncovered midpoint pair discards one duplicate distance. Tokens forcing \(u\in B\) need not be generated.
\item
  Enumerate unordered triples passing (1). Individual pruning \(2d_u+h_u+2\le T\) follows since the other two points have positive \(h\). A orders by increasing \(h\), bounds the cost by the first one or two new-distance sets and the smallest remaining \(h\), then merges the third set. B chooses a largest \(d\) first and counts the additional distances contributed by each subsequent point, stopping a pair when less than one unit remains for the last point. These are lower bounds for the left side of (1). No individual point besides the cheapest needs to satisfy the middle-stage test.
\item
  Independently of the anchored filters, run §3 for all cores with \(T\ge2k+4\), refining directly to \((9,14)\) from A's first stage or B's middle words. Use the respective lists in §3 and exclude any free candidate already in \(B\) or anchored. Keep the triples passing (1). For two free points require \(r\ge6\). The programs use the individual bound \(H\le r-2\) on the anchored points. They need not impose the stronger joint bound to obtain a finite list.
\item
  A counts distinct ordered differences and sums by sorting. B groups all ordered pairs by sum and joins ordered difference indices \((i,p)\) and \((q,j)\) whenever \(a_i+a_j=a_p+a_q\). These joins capture exactly all equalities \(a_i-a_p=a_q-a_j\), so the number of classes is the required difference cardinality. The whole terminal list is also checked with Python integer sets.
\end{itemize}

The two original programs produced identical sorted terminal records, including the core, the three extra values and both cardinalities.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(k\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Middle cores passing
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fine anchored cores
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Fine cores for free cases
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
All anchored tested
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
One free tested
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Two free tested
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
MSTD
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
10 & 4 & 6 & 0 & 0 & 0 & 0 & 0 \\
9 & 615 & 2,293 & 0 & 3 & 0 & 0 & 0 \\
8 & 22,171 & 274,551 & 0 & 613 & 0 & 0 & 0 \\
7 & 35,374 & 377,828 & 225 & 11,353 & 425 & 8 & 0 \\
\end{longtable}

The 12,402 records in \textnormal{output/terminal.txt} have SHA-256
\begin{center}\small 8b62ef4fcf3d487baa651c9f66615370f1922ccf5d9623646fa92c0e8c90bf28\end{center} There are 1,033 ties. These records are indexed by core and triple, not by affine equivalence class. The runner \textnormal{./run.sh} in the separate original reproducibility archive reconstructs them, compares both programs and rechecks the arithmetic; it is not part of this TeX source package. As all necessary cases fail strict dominance, the upper bound follows. The witness gives equality. \(\square\)

\section{6. Independent verification and limitations}\label{independent-verification-and-limitations}

The independent audit reconstructed the anchored and free-point searches from the frozen statement and proof before examining the original programs. Its anchored search used a dynamic program on subsets of core vertices to bound union coverage. The free-point reconstruction evaluated all 4,302,592 relevant capped core words including zero at the final cap; exactly 209, 8 and 8 cores had residual budget \(r=4,5,6\). With the weaker filtering described in the audit it found 495, 8 and 0 candidate triples for one, two and three free points, respectively. The 70 additional candidates all failed strict dominance. Restoring the original filters gave the same terminal rows. Both archived programs, built under undefined-behavior sanitization during the audit, and the new reconstruction agree byte for byte on the 12,402 rows (537,552 bytes). Of the 1,033 ties, 21 are not centrally symmetric. The records identify a core with its three points, not affine equivalence classes.

The independent reviewer also checked the identity \[
 |A-A|-|A+A|=2|R|+L_2+L_3-w-1,
\] where \(R\) denotes additional positive distances between the exceptional points not in \(D\cup U\), \(L_2\) counts duplicated remaining translate/double slots, \(L_3\) counts the three cross-sum slots lost to previous sums or one another, and \(w=T-\sum h_u-2|U|\). This identity held in all terminal records. Allowing just the extra-distance correction left 4,041 possible wins, adding \(L_2\) left 522, and including \(L_3\) left none.

Two independently enumerated bounded domains, which overlap, were additional checks \emph{not} used as universal coverage: all qualifying sets in \(\{a/4:-40\le a\le136,\ a\in\mathbb Z\}\) (35,846,384 sets) and in \(\{a+b\sqrt2:-10\le a\le34,\ a\in\mathbb Z,\ b\in\{-1,0,1\}\}\) (15,051,876 sets). Each had 42 ties and no strict wins. Additional finite checks involved 49,946 core-identity samples, 6,435 size-seven cores for preliminary equality partitions, 600 large-gap cores and 9,000 generated extensions. The stress variant raised the final caps and dropped the free-partner filter, yielding 14,234 rows with 1,309 ties and no strict wins. These diagnostics corroborate but do not replace the exact unbounded-to-finite reduction of Sections 1--5.

Lean 4.19.0 separately rechecked the archived auxiliary file, verifying an explicit natural-number witness, its signed integer sums/differences and duplicate removal, small Fibonacci membership and selected arithmetic consequences under stated assumptions. The witness theorem uses no axioms and the other reported dependencies are standard Lean axioms. This does not certify the real-set theorem, the Fibonacci classification, the compression, all loop coverage or the C++ execution. The archived audit supplied a separate successful Lean run after an initial runner lacked Lean on its PATH.

A subsequent scoped formalization under Lean 4.37.0-rc1 and Mathlib verifies the exact anchor candidate characterization, the cardinality of new distances from a free point, the real-set overlap inequality and the actual distinct-sum and signed-difference budgets (1) and (3). It also proves the cheap-point and free-partner charge consequences, including (4), and the exclusions of core sizes at least eleven and free-point cases with core size other than seven under the explicitly stated core deficit, support and representation bounds. Fourteen named theorem targets compile in the matching challenge/solution source, with only standard Lean axioms in the solution. The Fibonacci-specific hypotheses, the specialized one- and two-free reductions, index compression, complete enumeration and the full bound remain outside this formalization. The companion is an exact scoped verification of those named statements.

The ancillary files contain the exact two C++ certificate programs, small input cases, Python terminal checker, exact terminal list, both algorithm summaries and the independent rebuilt terminal list (byte-identical). From the extracted \texttt{anc/} directory, use GNU C++17 with signed 128-bit integers, Python 3.12+ and a shell. Run \texttt{python3 restore\_cpp.py} in that directory to recreate the exact C++ source bytes. Compile each original program using \texttt{g++ -x c++ -std=c++17 -O3 code/direct.cpp -o direct} (likewise \texttt{relations.cpp}); run each with an output filename argument, sort the terminal rows in the C locale and compare with \texttt{output/terminal.log}. Run \texttt{python3 code/check.py output/terminal.log} and compare output against \texttt{output/check.log}. The Python restore script writes the exact archived C++ source bytes; the .log suffix does not alter the original data bytes. The independent review reconstructed the same terminal list by a separate algorithm.

\section{7. Prior work and contribution}\label{prior-work-and-contribution}

Chu's deficit bound (Lemma 2.3), classification of coincidences (Lemmas 2.4--2.5) and compression technique (Lemma 2.6 and Appendix A) are prior work. The previously reported six-value witness and finite reduction in issue 45231 are expressly not claimed as original, nor are its reported preliminary exclusions. The archived prior-art screen had incomplete database and repository coverage; no comprehensive priority claim follows. Vincent Zhu's separate asymptotic result on Fibonacci density and the growth of $M(r)$ for $r\ge25$ explicitly leaves exact finite values, including $M(3)$, outside its scope. The fixed-count upper bound treated here is not an answer to other wildcard counts, the growth question or the separate density problem.

I designed the AI orchestration, including the research instructions and verification workflow. OpenAI GPT models assisted with proof development, computational certificate generation, manuscript preparation and the Lean formalization. Independent AI-assisted reviewers checked the mathematical arguments and exact evidence.

\section*{Public Lean source and mechanical verification}
The companion contains 14 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q21-fibonacci-sum-difference-lean/tree/da847cf36754e8d3af88f732c4e6766627c5a342}{Lean source} and \href{https://github.com/ZackaryLoevseth/q21-fibonacci-sum-difference-lean/actions/runs/52159087671}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Hùng Vi\d{\^e}t Chu, \emph{When Undergraduates Become Discoverers: Finite Reduction, MSTD Sets, and Fibonacci Numbers}, arXiv:2612.25432v1 (15 December 2026), Question 3.4, Lemmas 2.3--2.6 and Appendix A. \url{https://arxiv.org/abs/2612.25432v1}
\item
  ElonSG, trureturing issue \#45231 (17 December 2026), previously reported witness and partial work; see the version retrieved during the archived review. \url{https://github.com/the-omega-institute/trureturing/issues/45231}
\item
  Vincent Zhu, \emph{The sharp Fibonacci density in sets with more sums than differences},\newline iis:2612.01572v1 (17 December 2026), Theorem 1. \href{https://isitsolved.com/journal/2612.01572/the-sharp-fibonacci-density-in-sets-with-more-sums-than}{Is It Solved article}.
\end{enumerate}

\end{document}